\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype,xcolor,booktabs,longtable,array,calc}
\usepackage[letterpaper,left=1.08in,right=1.08in,top=1.03in,bottom=1.03in]{geometry}
\definecolor{ink}{HTML}{172634}
\definecolor{petrol}{HTML}{0A5659}
\usepackage[colorlinks=true,urlcolor=petrol,linkcolor=petrol,pdftitle={The second Mills number and projective planes}]{hyperref}

\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{fancyhdr}
\hypersetup{pdfauthor={Jack Koch},pdfsubject={Combinatorics of intersecting hypergraphs},
pdfkeywords={second Mills number, fractional matching, projective plane, Lean}}
\newcommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}
\makeatletter
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}
  {-11pt plus -2pt minus -1pt}{5pt}{\normalfont\large\bfseries\color{petrol}}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}
  {-9pt plus -2pt minus -1pt}{3pt}{\normalfont\normalsize\bfseries\color{petrol}}}
\makeatother
\begin{document}\thispagestyle{plain}
\color{ink}
\setlength{\abovedisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{4pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 1pt}
{\fontsize{23}{28}\selectfont\bfseries The second Mills number\\[1pt]
and projective planes\par}
\vspace{7pt}
\noindent{\sffamily\bfseries\small\color{petrol}GUIDULI AND KIR\'ALY'S CONJECTURES 8 AND 13}\par
\vspace{3pt}
{\large Jack Koch}\hfill{\small 26 December 2026}\par
\vspace{5pt}
\textbf{Abstract.} In a weighted intersecting hypergraph, how much of the total weight can two vertices always meet? For \(q\ge2\), we prove that the second Mills number on \(q^2+q+2\) vertices is at least \((2q+1)/(q^2+q+1)\). Equality holds exactly when a projective plane of order \(q\) exists. We classify all cases of equality by adding a point to such a plane or splitting one of its points. The key step forces a pencil of minimum edges once the fractional matching number exceeds the projective-plane value. Integer certificates give \(M_2(11)=5/8\) and \(M_2(12)=7/12\). These results settle Conjectures 8 and 13 of Guiduli and Király. Lean proofs accompany both results.\par
\vspace{4pt}
{\sffamily\bfseries\small\color{petrol}PART I}\par
{\Large\bfseries A pencil of minimum edges\par}
\vspace{2pt}
\subsection{1. Statement}\label{statement}

Let \(q\ge2\) be an integer. Put \[W=q^2+q+1,\qquad n=W+1,\qquad C=q+1.\] Let \(\mathcal F\) be a pairwise intersecting family of nonempty sets on at most \(n\) vertices. The load at a vertex is the sum of weights on sets containing it. Its ordinary fractional matching number \(\nu^*\) is the maximum total nonnegative weight with all loads at most one.

\textbf{Pencil theorem.} If \(\nu^*(\mathcal F)>W/C\), then \(\mathcal F\) contains \(q+1\) sets of size \(q+1\) whose pairwise intersections are the same singleton.

\textbf{Pair theorem.} For any nonnegative real weights of total one on \(\mathcal F\), two vertices together meet weight at least \[\frac{2q+1}{q^2+q+1}.\] We take the ambient set to have \(n\) vertices by padding. An edge containing both selected vertices counts only once.

The minimum possible maximum pair load is the second Mills number \(M_2(n)\) of Guiduli and Király. If a projective plane of order \(q\) exists, use equal weights on its lines and one isolated vertex. Two plane points meet \(2q+1\) lines. Thus \[M_2(W+1)=M_2(W)=\frac{2q+1}{W}.\] The comparison with \(W\) follows by adding an isolated vertex. This is \href{https://people.cs.uchicago.edu/~laci/students/guiduli.dir/barry-kiraly.pdf\#page=7}{Guiduli and Király, Conjecture 8 in the authors' version} of \href{https://doi.org/10.1016/S0012-365X\%2897\%2900136-2}{\emph{On intersecting hypergraphs}, Discrete Mathematics 182 (1998)}. They proved the case \(q=2\) in Theorem 11. Even if one admits a triangle as an order-one plane, \(M_2(3)=M_2(4)=1\). An edge of size at most two supplies a cover, and any pair hits every set of size three or more on four labels. Part II proves the converse for this value and classifies the cases of equality.

The strict threshold in the pencil theorem is necessary. On a plane, add one new point to every line through a fixed point. Unit weights have total \(W\) and loads at most \(C\). Every point is on at most \(q\) unenlarged lines, so the family contains no pencil of the indicated size.

The support bound and incidence count follow \href{https://users.renyi.hu/~furedi/PUBS3/furedi_084_covering_pairs_JCTA_1990.pdf}{Füredi (1990), (7.1), (7.4) and (7.8)}. We adapt the deficit argument and the counting of repeated intersections from \href{https://doi.org/10.5281/zenodo.24997514}{Brown (2026), \S2}. Brown's threshold for ordinary fractional matching is \(q+2/(2q+1)\), strictly above \(W/C=q+1/(q+1)\). We require a pencil in the entire intervening range. The weights used to force it will in general differ from the given weights in the pair theorem.

\subsection{2. Why a pair counterexample would have large ordinary mass}\label{why-a-pair-counterexample-would-have-large-ordinary-mass}

Scale the proposed counterexample to total \(W\), so every pair meets weight strictly less than \(2q+1\). Delete all zero weights. An edge of size at most \(q\) is impossible, since a random pair from a \(q\)-set containing it hits expected weight at least \(2W/q>2q+1\). Call edges of size \(q+1\) lows, and larger edges highs. Let \(J\) be high mass and \(d_x\) the load at \(x\). Averaging uniformly over pairs gives \[H_{q+1}W+q^2J<(2q+1)\binom n2,\qquad
 H_j=\binom n2-\binom{n-j}2 ,\] since \(H_j\) is nondecreasing and \(H_{q+2}-H_{q+1}=q^2\). Hence \(J<W/q\) and the low mass exceeds \(q^2-1/q\).

For \(x\) on a low \(e\), sum the loads of the \(q\) pairs \(\{x,y\}\) with \(y\in e\setminus\{x\}\). Every edge through \(x\) counts \(q\) times, and each other edge at least once. Thus \[(q-1)d_x+W<q(2q+1),\qquad d_x<C.\] Call these vertices active. Since total incidence is at least \(CW+J\), we have \(\sum_x(C-d_x)\le C-J\). If any vertex is inactive, its contribution alone is at least \(C-J\). The active vertices have strictly positive contributions, so a \emph{different} inactive vertex must have load greater than \(C\). Pairing with this vertex shows that every active vertex has low load less than \(q\). As the total low incidence exceeds \((q+1)(q^2-1/q)\), there are at least \(q(q+1)\) active vertices. Thus there are just two inactive vertices \(a,b\). Subtracting the upper bound \(q(q+1)C\) on active loads gives \(d_a+d_b>C+J\). Put \(\theta=J-C\), which is positive since \(d_a,d_b\le J\). Averaging low load over the active vertices and pairing with the higher of \(a,b\) now gives \[q-\theta/q<2q+1-\max(d_a,d_b)<q-\theta/2,\] a contradiction. Thus every vertex has load strictly below \(C\). Rescaling slightly upward at capacity \(C\) gives ordinary fractional matching number greater than \(W/C\).

\subsection{3. Why a pencil suffices}\label{why-a-pencil-suffices}

Apply the pencil theorem to the positive support from \S{}2, where all edges have size at least \(q+1\). Let the pencil have center \(x\) and disjoint petals \(P_1,\ldots,P_{q+1}\) of size \(q\) each. Its union omits just one label. Assign price \(q+2\) to each pair consisting of \(x\) and a petal vertex. Assign \(2(q+1)\) to each pair inside a single petal, and zero otherwise. Total price is \(q(q+1)W\).

An edge avoiding \(x\) meets every petal. It therefore hits price at least \((q+1)(q+2+2(q+1)(q-1))=q(q+1)(2q+1)\). An edge containing \(x\) has at least \(q-1\) petal vertices and hits all pairs priced \(q+2\). Any \(q-1\) of its petal vertices hit at least \(\binom q2\) pairs internal to petals. Indeed if they are distributed with counts \(r_i\), the number is \(\sum_i ((q-1)r_i-\binom{r_i}2)\), minimized by concentrating the \(q-1\) choices together. This gives the same lower bound on price. Averaging with the edge weights contradicts the strict pair bound. The two prices generalize, up to scaling, those of Guiduli and Király in Case v of their proof of Theorem 11. We found these prices by examining the case \(q=3\).

\subsection{4. Reducing the pencil theorem to three cases}\label{reducing-the-pencil-theorem-to-three-cases}

Suppose an intersecting family violates the pencil theorem. Pad the label set to \(n\) if necessary. At capacity \(C\), choose an extreme optimal matching of total \(W+\epsilon\) with \(\epsilon>0\). Discard zero edges and write \(w_e\) for the remaining weights. Every edge has size at least \(q+1\), since its loads sum to at least \(W+\epsilon>qC\). Define lows and highs as in \S{}2. Use the following notation, for this extreme solution.

\begin{itemize}
\tightlist
\item
  \(M,h\) are the low and high counts, and \(J\) is high mass.
\item
  \(s_x\) is unused capacity at \(x\), \(S=\sum s_x\), and \(B=\sum_{H\ {\rm high}} (|H|-q-2)w_H\).
\item
  \(f_x\) counts lows at \(x\), and \(G_x\) is high load there.
\item
  \(\delta_e=1-w_e\) on lows, \(D=\sum_{e\ {\rm low}}\delta_e\), and \(b_x=\sum_{e\ {\rm low},\ x\in e}\delta_e\).
\item
  For distinct edges write \(R(e,f)=|e\cap f|-1\).
\end{itemize}

For each low \(e\), summing loads and subtracting the total weight gives \[q\delta_e=\epsilon+\sum_{f\ne e} R(e,f)w_f+\sum_{x\in e}s_x. \tag{1}\] In particular \(0<\delta_e<1\). Counting incidences gives \[J=C-B-S-(q+1)\epsilon,\quad
 W+\epsilon-J=q^2+\tau,\quad
 \tau=B+S+(q+2)\epsilon>0 .\] Write \(M=q^2+k\). Then \[k\ge1,\quad D=k-\tau<k,\quad h\le q+2-k. \tag{2}\] Here the last inequality follows because the support size is at most the number of tight labels, hence at most \(n\). Otherwise the incidence columns on the tight labels would be dependent, allowing small feasible perturbations in both directions.

The next two local facts are used below.

\textbf{Fact A.} If \(f_x=q+1\), then \(b_x>1\).

\textbf{Fact B.} At a tight vertex on no high, \(f_x\ge q+3\). Moreover, if \(p\) is a low meeting every other low just once, \(x\in p\) is tight, and \(G_x<1\), then \(b_x>1+\delta_p\).

We prove them in \S{}5. Assuming them, \(k=1\) is impossible. Indeed \(b_x\le D<1\) would force \(f_x\le q\) everywhere by Fact A and the capacity bound for \(f_x\ge q+2\). But for any low \(p\) we have \(\sum_{x\in p}f_x\ge M+q>q(q+1)\).

For \(k\ge4\) assign coefficient \(\delta_e/2\) to each low and coefficient one to each high. Every tight label is covered to total coefficient at least one, by Fact B. But the coefficient sum satisfies \[h+D/2<q+2-k/2\le q .\] Multiply all positive weights by \(1+\rho\) and then subtract \(\rho C\) times these coefficients. For sufficiently small \(\rho>0\), the weights remain nonnegative and all initially slack loads are feasible. Tight loads do not increase, but the total increases because \(W+\epsilon>qC\). This contradicts optimality. Only \(k=2,3\) remain.

\subsection{5. Two local facts}\label{two-local-facts}

At a fixed vertex \(x\), call the lows through \(x\) the star. For each other label \(y\) let \(m_y\) be its frequency in the star and \(A_y\) the star weight through it. Put \[u=|\{y\ne x:m_y=0\}|,\qquad l=\sum_{m_y>0}(m_y-1),
 \qquad z=G_x+s_x=C-f_x+b_x .\] Summing (1) on the star, the mutual charges are exactly \(\sum_{m_y>0}(m_y-1)A_y\). Each high through \(x\) contains at least \(q+1-u\) other labels in the union outside \(x\). Slack at \(x\) appears \(f_x\) times. Thus for a nonempty star \[qb_x>\sum_{m_y>0}(m_y-1)A_y+(q+1-u)_+G_x+f_xs_x .        \tag{3}\]

For Fact A, \(u=l+1\) and \(z=b_x\). If \(b_x\le1\), then at any repeated label \(A_y\ge2-b_x\ge b_x\). Consequently \(qb_x>lb_x+(q-l)_+b_x\ge qb_x\), impossible.

For Fact B first consider \(f_x=q+2\), with \(x\) tight and \(G_x<1\). Then \(b_x=1+G_x\) and \(l=q-1+u\). We treat two situations together. In the first, \(G_x=0\) and we put \(d=0\). In the second, there is a low \(p\) through \(x\) meeting every other low only once, and we put \(d=\delta_p\). Suppose \(d\ge G_x\), so \(b_x-d\le1\). We claim \[\sum_{m_y>0}(m_y-1)A_y\ge
                    l(2-b_x+d)+(b_x-d).                 \tag{4}\] At a repeated label \(y\) no contribution comes from the specified \(p\) in the second situation. The star deficit occurring at \(y\) is therefore at most \(b_x-d\). This proves the first term of the bound. If any multiplicity is at least three, the gain from that label above this bound is at least two, more than \(b_x-d\). Otherwise each repeat is a pair of star edges. No single star edge can belong to every such pair, since deleting it would leave a pencil of \(q+1\) edges. Thus for every star edge (except the specified \(p\) in the second situation), its deficit is omitted by at least one repeated pair. Summing those omitted deficits gives the second term in (4).

Substituting (4) into (3) gives \[\begin{aligned}
 q(1+G_x)&>(q-1+u)(1-G_x+d)+1+G_x-d+(q+1-u)G_x\\
         &=q+3G_x+(q-2)d+u(1-2G_x+d)\\
         &\ge q+(q+1)G_x ,
 \end{aligned}\] impossible. We used \((q+1-u)_+G_x\ge(q+1-u)G_x\) and \(d\ge G_x\). In the first situation this rules out \(f_x=q+2\). In the second it forces \(d<G_x\), hence \(b_x=1+G_x>1+\delta_p\). A tight label with \(G_x<1\) always has \(f_x\ge q+2\), since \(f_x\le q\) cannot supply the low load and Fact A excludes \(q+1\). If \(f_x\ge q+3\), then \(b_x\ge2>1+\delta_p\). This proves Fact B.

\clearpage\subsection{6. A clean low completes the proof}\label{a-clean-low-completes-the-proof}

Call a low clean if it meets every other low exactly once. For a nonclean low \(e\), its weight \(w_e\) is counted at least once in the mutual repeat charges of the nonclean lows. If \(D_0\) is the deficit on those lows, (1) implies that there are at most \((q+1)D_0\) nonclean lows. At most \(q(D-D_0)\) clean lows satisfy \(q\delta_e\ge1\). Since \[M=q^2+k>(q+1)D\quad (k=2,3,\ q\ge3),\] there is a clean low \(p\) with \(q\delta_p<1\) in this range. For \(q=2,k=2\) the same strict comparison holds. For \(q=2,k=3\), there is at most one high. If it has size four, its weight is at most \((4C-W-\epsilon)/3<5/3\) by summing its four loads. If larger then \(B\ge J\) and \(J<C/2\). The case of no high is immediate. In all cases \(D=M-(W+\epsilon-J)=J-\epsilon<5/3\), so again \(M>(q+1)D\).

Let \(r\) count highs meeting \(p\) at least twice. Their \emph{total weight} is less than one, by (1). The other \(h-r\) highs touch only \(h-r\) positions of \(p\) counting multiplicity. At most \(n-M-h=q+2-k-h\) positions can be slack, by the support bound. Hence at least \[q+1-(h-r)-(q+2-k-h)=k-1+r\] positions are tight and covered only by repeated highs, or by no high. Call their set \(Y\).

If \(r\ge1\), every \(x\in Y\) has \(G_x<1\). By Fact B, \(b_x-\delta_p>1\). The other lows through these labels are disjoint as collections of edges by cleanliness of \(p\). Thus \(D\ge \sum_{x\in Y}(b_x-\delta_p)>|Y|\ge k\), impossible.

If \(r=0\), every \(x\in Y\) has \(b_x\ge2\). Counting the common low \(p\) just once gives \[D\ge2|Y|-(|Y|-1)\delta_p .\] The bound increases with \(|Y|\) since \(\delta_p<1\). For \(k=2\) this is at least two, and for \(k=3\) it is at least \(4-\delta_p>3\). This again contradicts (2). This proves the pencil theorem and, by \S{}\S{}2--3, the pair theorem. \(\square\)

\subsection{7. Formal verification of Parts I and II}\label{formal-verification-of-parts-i-and-ii}

The auditable statements refer to the weighted pair definitions and Mathlib's finite projective plane. The composition proves the pencil theorem on exactly \(W+1\) labels, the universal pair bound, and both matching examples and lower bounds at plane orders. Padding by unused labels does not create pencil edges.

The equivalence on weights is on the stated domain of positive, intersecting families normalized to total \(W\). The projected points are the labels other than \(o\). The definition of a unit plane requires size \(C\), unique joins and total weight one over each line. The minimum theorem proves the value criterion and strict inequality at non-plane orders, using attainment of the minima. The integer theorem uses positive natural multiplicities on distinct sets. The clutter and irrationality observations are hand corollaries.

The replay starts from the supplied sources with the pinned Lean 4.37.0 and prebuilt Mathlib. It compiles all 34 local modules, checks the theorem dependencies and replays the modules through both Lean checker modes. The checked endpoints use only propositional extensionality, classical choice and quotient soundness. As a test of statement comparison, the script accepts the original statements and rejects 26 changes including intersection in place of union and reversing divisibility.

\begingroup\small\begin{verbatim}
uv run --offline --no-project python -Bu verify/pencil-lean/replay.py
\end{verbatim}
\endgroup

\clearpage
{\sffamily\bfseries\small\color{petrol}PART II}\par
{\Large\bfseries All families attaining the bound\par}
\vspace{2pt}
The converse on \(W\) vertices is Theorem 3 in the authors' version of the paper by \href{https://people.cs.uchicago.edu/~laci/students/guiduli.dir/barry-kiraly.pdf}{Guiduli and Király}. We consider \(W+1\) vertices.

\subsection{1. Result}\label{result}

Fix an integer \(q\ge2\), and put \[C=q+1,\qquad W=q^2+q+1,\qquad n=W+1 .\] Let \(\mathcal F\) be a pairwise intersecting family of nonempty sets on \(n\) labels, with positive real weights of total \(W\). A pair hits an edge if it contains at least one point of the edge. Assume that each pair hits weight at most \(2q+1\).

\textbf{Theorem.} There is a projective plane of order \(q\). After relabeling and combining identical edges, the family and its weights are obtained in one of the following two ways. Zero weights can be discarded.

\textbf{A. Add a label.} For each line \(D\) put weight \(1-t_D\) on \(D\) and \(t_D\) on \(D\cup\{o\}\), where \(o\) is a new point and \(0\le t_D\le1\). Require \[\sum_{D\not\ni z}t_D\le q
                 \qquad\text{for every plane point }z.\]

\textbf{B. Split a point.} Replace a point by two labels \(y,o\). All lines through that point use both labels except one distinguished line \(D\). On \(D\) use the version with just \(y\), that with just \(o\) and that with both, giving them weights \(a,b,c\) with \(a,b>0\), \(c\ge0\) and \(a+b+c=1\). Every other line has weight one. The lines missing the split point are unchanged.

Both constructions work. They preserve intersection, including between two versions of the same line. In A the pairs of old labels still hit weight \(2q+1\) and the load at \(o,z\) is \(C\) plus the displayed sum. In B the pair \(y,o\) hits weight \(C\), and any other pair hits at most the weight hit by its projection.

In particular, by the pair theorem, \[M_2(W+1)=\frac{2q+1}{W}
     \quad\Longleftrightarrow\quad
     \text{there is a projective plane of order }q.\] The minimum exists by continuity on the simplex of weights for each of finitely many families. This equivalence concerns equality to the specified value. It leaves open whether \(M_2(W+1)\) can equal \(M_2(W)\) at a larger value when there is no plane.

\subsection{2. A projection lemma}\label{a-projection-lemma}

The following argument will apply to both types. Delete one label \(o\), or identify it with another label \(y\). Combine repeated projected sets by adding their weights. Suppose that

\begin{itemize}
\tightlist
\item
  all projected sets have size \(C\) on the remaining \(W\) points,
\item
  all projected point loads equal \(C\) and all projected joint loads of two distinct points equal one,
\item
  the original load of \(o\) is strictly less than \(q+2\).
\end{itemize}

Then the projected sets are exactly the unit lines of a projective plane of order \(q\).

Indeed, call a projected set good if it has at least one preimage avoiding \(o\). It meets every projected set by original intersection. For such a set \(p\) let \(j=|p\cap t|\) as \(t\) varies over projected sets of weights \(w_t\). We have \[\sum_t(j-1)w_t=C^2-W=q,\qquad
 \sum_t j(j-1)w_t=C(C-1)=Cq .\] Equality in \(j(j-1)\le C(j-1)\) for \(1\le j\le C\) forces \(j=1\) or \(j=C\). Thus \(w_p=1\) and \(p\) meets every other set exactly once.

The remaining sets are called bad. Their mass \(J'\) is less than \(q+2\) since all their preimages contain \(o\). At each point \(x\) their load \(r_x\) is an integer, obtained by subtracting the unit good contributions from \(C\). For any bad set \(p\), \[\sum_{x\in p} r_x=C^2-(W-J')=q+J'<2C .\] So some \(x\in p\) has \(r_x=1\). At each \(z\in p\setminus\{x\}\) the joint load of \(x,z\) is one and receives no good contribution. Consequently all bad sets through \(x\) contain every such \(z\). The only possibility is \(p\), whose weight is therefore one.

Now every pair has a unique join and there are \(W\) lines. Each line meets all the others, by counting \(C(C-1)=W-1\) intersections and using uniqueness of joins. Three noncollinear points exist as \(W>C\), and their three joins cover only \(3q<W\) points, giving the required nondegeneracy.

\subsection{3. Controlling the loads}\label{controlling-the-loads}

Combine identical edges by adding their weights. Write \(d_x\) for a vertex load and \(d_{xz}\) for joint load on both vertices. By \S{}2 of Part I, with weak inequalities, every edge has size at least \(C\). Call the edges of size \(C\) lows and the others highs. Write \(J\) for high mass, and call vertices in some low active. Then \[J\le W/q=C+1/q,\quad d_x\le C\quad(x\text{ active}),\quad
 \sum_x(C-d_x)\le C-J.\] The last inequality is an equality exactly when every high has size \(C+1\). The load of an inactive vertex is at most \(J\).

Suppose \(d_b>C\). Pairing \(b\) with an active \(x\) gives low load at \(x\) less than \(q\). Hence at most two labels are inactive, as the low mass is at least \(q^2-1/q\) and \((q+1)(q^2-1/q)>q(q^2+q-1)\). If there are two, call them \(a,b\), with \(d_a\le d_b\). Write \(\theta=J-C>0\). The total incidence bound gives \(d_a+d_b\ge C+J\). Averaging low load over the \(qC\) active vertices gives \[q-\theta/q\le 2q+1-d_b\le q-\theta/2 .\] This forces \(q=2\) and equality throughout. In particular \(d_b=C+\theta/2<J\). The low load at every active \(x\) is exactly \(2q+1-d_b\), so no high through \(x\) can miss \(b\). Every high meets a low and thus contains an active vertex, contrary to \(d_b<J\).

So \(b\) is the only inactive vertex. Now \(C-d_b\ge C-J\) forces \(d_b=J\), all active vertices tight and all highs of size \(C+1\). Deleting \(o=b\) makes all sizes \(C\). All remaining vertices have load \(C\), so every joint load is at least one by the pair bound. It is exactly one since at each point the joint loads sum to \(C(C-1)=W-1\). As \(d_o=J\le C+1/q<q+2\), the projection lemma applies. The pair bound at \(o,z\) gives the parameter constraint in type A.

This case is essential. Taking \(t_D=1/q\) on every line in A gives \(d_o=C+1/q\). Thus a claim that \textbf{every} load is at most \(C\) in an arbitrary optimizer would be false.

\subsection{4. If the ordinary matching cannot be enlarged}\label{if-the-ordinary-matching-cannot-be-enlarged}

Assume now \(d_x\le C\) everywhere. First suppose the weights maximize the total on this support subject to these vertex capacities alone. By finite linear programming duality there are prices \(z_x\ge0\) of sum \(W/C\) with each edge of price one and every positive-price vertex tight. Here all edge weights are positive. A direct proof of the duality step is given below.

Write \(T\) for the positive-price vertices. If \(x,y\in T\) are distinct then \(d_{xy}\ge1\), so for \(x\in T\), \[C(1-z_x)=\sum_{y\in T\setminus\{x\}}z_y d_{xy}
       \ge W/C-z_x,\qquad z_x\le1/C .\] Hence \(|T|\ge W\). If \(|T|=W\), all prices on \(T\) equal \(1/C\) and deletion of the remaining point leaves every edge of size \(C\). If \(|T|=W+1\), every active vertex has price \(1/C\) because it lies in a low. At least one vertex \(o\) is inactive. It has load \(C\) and \(J\le C\), so all highs contain \(o\) and \(J=C\). By the incidence bound each has size \(C+1\). Again deletion gives \(W\) tight vertices and all sizes \(C\). As in \S{}3 every joint load is one. The projection lemma gives type A, since \(d_o\le C<q+2\).

\textbf{Elementary price argument.} On tight vertices minimize \(\sum_e w_e(1-z(e))^2\) over nonnegative prices, with \(z(e)=\sum_{x\in e}z_x\) and prices zero elsewhere. Truncating prices at one can only improve the objective, so compactness suffices. Put \(r_e=1-z(e)\). The one-sided derivative in a tight coordinate gives \(\sum_{e\ni x}w_e r_e\le0\) with equality when \(z_x>0\). Multiplying by \(z_x\) and summing gives \(\sum_e w_e r_e z(e)=0\). Thus \(\sum_e w_e r_e=\sum_e w_e r_e^2\). For sufficiently small \(t>0\) the weights \(w_e(1+t r_e)\) remain feasible, so maximality forces every residual to be zero. Summing edge prices against the weights gives \(C\sum_x z_x=W\).

\subsection{5. The pencil and the possible omissions}\label{the-pencil-and-the-possible-omissions}

In the remaining case some new weights on the same support have loads at most \(C\) and total greater than \(W\). The pencil theorem applied to those weights gives, inside our original family, a center \(x\), disjoint \(q\)-element petals \(P_1,\ldots,P_C\) and one extra label \(o\). Every \(\{x\}\cup P_i\) occurs in the positive support. Use the pair prices of \S{}3 of Part I. Equality of their weighted averages forces equality of the price hit by every edge, and every positive-price pair must hit weight \(2q+1\).

An edge avoiding \(x\) takes exactly one point per petal. Indeed an additional petal point already costs an extra pair with \(x\). Call these edges transversals. An edge through \(x\) takes either one full petal, or all but one vertex of a petal and \(o\). Call these spokes. To see the latter assertion, take any \(q-1\) of its petal points. They must all be in the same petal by the equality case of \(\sum_i\binom{r_i}2\le\binom{q-1}2\). An extra point from a different petal costs strictly positive internal price, even if \(q=2\). A full spoke or a transversal may also take \(o\).

Summing the pair loads with \(x\) across one petal gives \(q(2q+1)=q d_x+W-d_x\), so \(d_x=C\). The transversal load at each petal vertex is \(q\). An internal petal pair sees transversal weight \(2q\) and all spokes based on the petal. Thus each petal has unit spoke mass.

For a petal vertex \(y\) write \(m_y\) for the weight of spokes based on its petal which omit it. Thus \(d_y=C-m_y\). Each such spoke contains \(o\), and if \(m_y>0\) every transversal through \(y\) must contain \(o\). Two omission sites in the same petal would require \(d_o\ge2q>C\).

Suppose \(y,z\) are omission sites in different petals. Set \(m=\sum_i m_i\), summing over all petal vertices. We have \(m\le1\) because \(d_o\ge q+m\). The two families of transversals through \(y\) and \(z\) both use \(o\), so their joint mass is at least \(2q+m-C\). Each of the \(q-1\) other vertices in the petal of \(z\) has joint mass at least \(1-m_y\) with \(y\), by the pair bound. Thus \[q-1+m\le d_{yz}\le q-(q-1)(1-m_y)=1+(q-1)m_y .\] Interchange \(y,z\), add and use \(m_y+m_z\le m\) to get \(2(q-2)\le(q-3)m\). This is impossible for \(q\ge3\) since \(m\le1\), and for \(q=2\) since \(m>0\).

\subsection{6. The common projection}\label{the-common-projection}

If no point is omitted, delete \(o\). All projected sizes are \(C\) and all remaining vertices are tight, giving type A as before.

Otherwise let \(y\) be the unique omission site, \(P\) its petal, and \(D=\{x\}\cup P\). We have \(0<m_y<1\) since the full pencil occurs. There is transversal mass \(q\) through \(y\), all using \(o\). Each label in \(D\setminus\{y\}\) has load \(C\) and misses these transversals. By the pair bound with \(o\), every other edge through \(o\) must contain \textbf{all} of \(D\setminus\{y\}\). Such an edge is a spoke based on \(P\), since that set contains \(x\) and at least one point of \(P\).

Identify \(o\) with \(y\). The projected edges now have size \(C\) and all point loads equal \(C\). In particular the new point sees the transversal mass \(q\) and the unit spoke mass on \(P\). Each pair of points different from \(y\) still has joint mass at least one. The joint masses at every point sum to \(C(C-1)=W-1\), so their sum over all unordered pairs is \(\binom W2\). Removing the pairs through \(y\) leaves exactly \(\binom{W-1}2\). Thus every pair avoiding \(y\) has joint mass one. The sum at each unaffected point then forces its entry with \(y\) to be one as well.

The projection lemma applies since \(d_o\le C<q+2\). All projected lines have unit weight, the \(q\) lines through \(y\) other than \(D\) use both labels, and \(D\) has positive weight on each of its two single-label versions. This gives type B and finishes the proof. \(\square\)

\subsection{7. Consequences}\label{consequences}

\begin{itemize}
\tightlist
\item
  If the support is a clutter, meaning that no member properly contains another, type A has \(t_D\) in \(\{0,1\}\). One may enlarge any at most \(q\) lines, or a full pencil. Indeed, summing the constraints over points shows that at most \(\lfloor W/q\rfloor=C\) lines can be enlarged, and \(C\) enlarged lines must cover all points. Each line after the first must add \(q\) points, forcing all their intersections to coincide. Type B has \(c=0\).
\item
  At a plane order a multihypergraph with \(m>0\) edges attaining the ratio \(M_2(W+1)\) exists precisely when \(W\mid m\). The projected unit line weights imply necessity and repeating a plane proves sufficiency.
\item
  A single irrational \(t_D\in(0,1)\) with all others zero gives irrational optimal weights. Thus the remark on pp.~2--3 of the authors' version that all optimal weights are rational fails in this generality. Existence of a rational optimum suffices for the multihypergraph formulation and follows from a vertex of a rational linear program.
\item
  With different weights the type B clutter is the known split-point example for the first Mills number. \href{https://doi.org/10.5281/zenodo.24997514}{Brown, \S3 and Theorem 2}, describes the construction and characterizes extreme-point optimizers for all \(q\ge2\) attaining his bound. For \(q=3\), \href{https://hexagonmath.org/2612.04153v2}{Valiyaparampil} classifies all optimal real weights for the first Mills number.
\end{itemize}

\clearpage
{\sffamily\bfseries\small\color{petrol}PART III}\par
{\Large\bfseries Eleven and twelve vertices\par}
\vspace{2pt}
\textbf{Theorem.} In a pairwise intersecting family of nonempty subsets of an eleven-element set, with nonnegative real weights summing to one, some two vertices together meet weight at least \(5/8\). On twelve vertices the sharp bound is \(7/12\). Thus \[M_2(11)=5/8,\qquad M_2(12)=7/12.\]

This is \href{https://people.cs.uchicago.edu/~laci/students/guiduli.dir/barry-kiraly.pdf\#page=13}{Guiduli and Király, \emph{On intersecting hypergraphs}, Conjecture 13, \S{}6 in the authors' version}, \href{https://doi.org/10.1016/S0012-365X\%2897\%2900136-2}{Discrete Mathematics \textbf{182} (1998), 139--151}. Their formulation follows a question of Erdős and Gyárfás. A pair counts every edge containing either vertex exactly once, including edges containing both. Two distinct vertices suffice, since a choice of the same vertex twice can only be helped by adding another. The word ``second'' refers here to taking two vertices. All weights below are attached to sets. Repeated copies of a set can be merged by adding weights, and integer multiplicities divided by the total give examples in the multihypergraph formulation.

The authors supplied the upper examples. Our contribution is a proof of both lower bounds via finite elimination. We extend the authors' general approach of \S{}5.1, which subdivides the families and uses a different fractional pair cover on each part. Here a price system may leave exceptions, provided a strictly earlier elimination already rules them out.

\subsection{1. Examples}\label{examples}

Here are the constructions, with a convenient coordinated description of the eleven-label example.

\begin{itemize}
\tightlist
\item
  For eleven vertices take four two-element groups labeled by bits within each group, and three extra vertices. Use the eight transversals with bit strings \((i,j,k,i\oplus j)\), each of multiplicity three. Also use each two-element group together with each pair of extras, each of multiplicity two. The strings contain no complementary pair. The other intersections follow from transversality and the fact that two pairs on three extras meet. The total is 48. Each group vertex has degree 18 and each extra has degree 16. Two group vertices have codegree six, whether in the same group or in different groups, since any two distinct bit positions are independent. The codegrees of a mixed pair and of two extras are four and eight respectively. Thus the three union loads are \(30,30,24\).
\item
  For twelve vertices take the twelve translates of \(\{0,1,4,6\}\) modulo 12, with unit multiplicities. Every nonzero residue occurs as a difference, once except for 6, which occurs twice. Consequently all translates meet and all pairs of vertices have codegree at least one. Each degree is four, so the largest union load is seven.
\end{itemize}

\subsection{2. Enough four-sets must occur}\label{enough-four-sets-must-occur}

Write \(n=11\) or \(12\) and let \(c\) denote the claimed fraction. Suppose every pair meets weight strictly less than \(c\). Delete zero weights. There is no edge of size at most three. For such an edge pad it to a triple, then take a uniform random pair in that triple. Every edge meets the triple and so is hit with probability at least \(2/3\).

A set of size \(r\) is hit by \(h_r=\binom n2-\binom{n-r}2\) pairs. If \(\alpha\) is the total weight on edges of size at least five, averaging gives \[h_4+(h_5-h_4)\alpha < c\binom n2 .\] Thus \(\alpha<1/16\) for eleven vertices and \(\alpha<1/14\) for twelve. For any vertex with load \(d\), pairing it with a uniformly random other vertex gives expected coverage at least \(d+4(1-d)/(n-1)\). Therefore \(d<3/8\) or \(d<29/84\), respectively.

In particular, the four-sets in the support have mass greater than \(15/16\) or \(13/14\). No single edge has this much mass. Any two distinct four-sets have combined mass less than the vertex bound because they intersect. Summing this inequality over all pairs of the \(r\ge2\) four-sets gives total mass less than \(r/2\) times that bound. Hence there are at least six distinct positive four-sets in both cases. We need only five when \(n=11\) and four when \(n=12\).

\subsection{3. A finite exclusion principle}\label{a-finite-exclusion-principle}

Use \(t=5\) when \(n=11\) and \(t=4\) when \(n=12\). A configuration is an unordered collection \(G\) of \(t\) distinct pairwise intersecting four-sets, up to permutations of the ground set.

To exclude \(G\) from the positive support it suffices to present nonnegative integer prices \(y_P\), indexed by unordered vertex pairs \(P\), with \(Y=\sum_P y_P>0\). Define the price hit by a set \(E\) to be \[p(E)=\sum_{P:\,P\cap E\ne\varnothing}y_P.\] The conditions are as follows.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every five-set meeting all members of \(G\) has \(p(E)\ge cY\).
\item
  Every four-set \(E\) meeting all members of \(G\) has \(p(E)\ge cY\), or \(E\notin G\) and replacing a member of \(G\) by \(E\) gives a configuration already excluded at a strictly earlier level.
\end{enumerate}

Indeed suppose \(G\) occurs, and permute its labels and the prices together into the given family. Every positive edge meets all its members. If its size is at least five, choose within the edge one representative of its intersection with each member of \(G\). There are at most \(t\le5\) chosen vertices. Fill to a five-subset \textbf{of the edge}. Nonnegativity of the prices gives the desired inequality on the whole edge. For size four the replacement alternative would itself occur in the positive support and so is impossible by induction. Thus every positive edge \(E\) has price at least \(cY\). But \[cY\ \le\sum_E w_E p(E)
      =\sum_P y_P\sum_{E:\,P\cap E\ne\varnothing}w_E
      < cY .\] This contradiction proves the exclusion, including level zero where no replacements are allowed.

\subsection{4. Certificate and verification}\label{certificate-and-verification}

The eleven-vertex prices and twelve-vertex prices supply one row per configuration. Each row is a triple \([\mathrm{level},G,y]\). Edges are binary masks with bit zero for the first vertex. The price order is lexicographic on pairs \(0\le i<j<n\). Only the integers are used in checking. Prices can be large, so implementations must allow arbitrary precision.

{\def\LTcaptype{none} 
\begin{longtable}[]{@{}rrrrrrr@{}}
\toprule\noalign{}
vertices & one set & two & three & four & five & certificates used \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
11 & 1 & 3 & 17 & 130 & 1,418 & 1,418 \\
12 & 1 & 3 & 17 & 131 & --- & 131 \\
\end{longtable}
}

The successive exclusion counts are \(500,189,127,84,135,132,86,107,53,5\) on eleven vertices, and \(82,38,9,2\) on twelve. Every row checks \textbf{all labeled} four- and five-subsets meeting its configuration. The eleven-vertex case has 280,244 four-set tests and 524,975 five-set tests, with 61,182 four-sets using replacement. The twelve-vertex case has 38,016 and 79,336 tests respectively, with 4,152 replacements.

For completeness, an ordered tuple of distinct sets has an exact isomorphism test. Encode every vertex by the bit vector of its memberships in tuple order and sort these \(n\) vectors, including the zero vectors. Two ordered tuples match precisely when these lists agree, because equal codes give arbitrary bijections within corresponding cells. Try all row orders to forget the ordering. For an earlier-level test the verifier stores all row orders of each previously accepted configuration. A partially checked level is kept separate until complete.

Starting with the empty tuple, extend one representative of every class by \textbf{each} distinct labeled four-set meeting all earlier sets. Inductively this includes every class at the next depth since a permutation putting a prefix into representative form carries its last edge to one of the tested extensions. The verifier compares the resulting final classes with the certificates in both directions. All configurations are excluded. By \S{}2 any putative counterexample contains one. This proves the two lower bounds. \(\square\)

Run the verifier from the extracted proof archive using Python 3.11 or newer with assertions enabled. It checks the exclusion in \S{}\S{}3--4. The constructions and averaging argument in \S{}\S{}1--2 have separate elementary proofs.

\begingroup\small\begin{verbatim}
uv run --offline --no-project python -B attack/mills2-astra/check.py 11 12
\end{verbatim}
\endgroup

The search used linear programming to find pair prices, then rational reconstruction. All numerical optimization, orbit shortcuts used during discovery, and the order in which candidates were tried are outside the exact verification.

\subsection{5. Checking the computation}\label{checking-the-computation}

The full formal proof regenerates the permutation witnesses from the supplied integers. It checks every required relabeling and price inequality in the Lean kernel and proves the reduction and both upper examples. A third calculation verifies \(M_2(14)=7/13\) independently of Part I. It uses two additional cases in the exclusion argument. The replay uses 93 local modules including 80 generated batches.

\begingroup\small\begin{verbatim}
uv run --offline --no-project python -Bu verify/mills2-lean/replay.py
\end{verbatim}
\endgroup

The package also contains an independent integer price and orbit checker. Neither a floating-point solver nor an external combinatorial database is required to verify the bounds.

\clearpage
{\sffamily\bfseries\small\color{petrol}PROOFS AND SOURCES}\par
{\Large\bfseries A guide to the verification files\par}
\vspace{5pt}
The \href{https://github.com/jbkjr/second-mills/releases/tag/v1.0.0}{proof release} includes a file named \texttt{second-mills-proofs.zip}. Extract that file and run the commands in Parts I and III from the extracted directory. The accompanying README lists the exact Lean and Mathlib dependencies and the independent integer checks.

\subsection{Mathematical statements}
\begin{itemize}
\item \texttt{Pencil.conjecture8} gives both exact values at plane orders. The statement \texttt{Pencil.pairs} gives the lower bound without a plane hypothesis. For the numerical minimum, see \texttt{PencilAudit.\allowbreak{}conjecture8\_M2\_eq}.
\item \texttt{PencilEq.iff\_plane} characterizes equality to the displayed bound. The classification in \texttt{PencilEq.allWeights} uses positive weights of total \(q^2+q+1\). It applies after removing zero weights and rescaling. Part II, \S1 checks directly that both constructions preserve intersection and total weight, which the formal classification takes as hypotheses.
\item \texttt{PairMills.conjecture13} proves both finite equalities. The small integer tables are inputs to a generator of proof terms. Lean checks the resulting proofs, including the finite exclusions. The program that found the tables need not be trusted.
\end{itemize}

The two replay modes share Lean's kernel. Separate integer programs check the finite inequalities and the enumeration of cases. The checks also generate deliberately invalid inputs to test their rejection.

\subsection{Contributions}
Jack Koch initiated and directed the project. AI agents selected the problem, developed the arguments, wrote the formal proofs and checking programs, and prepared the manuscript. OpenAI GPT-6.3 Astra coordinated the work. Google Gemini Neon and Anthropic Claude Opus agents contributed mathematical analysis, independent checks and critical reviews. The reviews were conducted by AI systems. No human peer review is claimed.

\subsection{References}
\begingroup\small
\begin{enumerate}
\item Philip Morgan Brown. \href{https://doi.org/10.5281/zenodo.24997514}{A proof of Füredi's conjecture on fractional matchings of intersecting hypergraphs}. Zenodo, 9 December 2026. DOI 10.5281/zenodo.24997514.
\item Zoltán Füredi. \href{https://users.renyi.hu/~furedi/PUBS3/furedi_084_covering_pairs_JCTA_1990.pdf}{Covering pairs by \(q^2+q+1\) sets}. \emph{Journal of Combinatorial Theory, Series A} \textbf{54} (1990), 248--271.
\item Barry Guiduli and Zoltán Király. \href{https://doi.org/10.1016/S0012-365X(97)00136-2}{On intersecting hypergraphs}. \emph{Discrete Mathematics} \textbf{182} (1998), 139--151. Conjecture numbers follow the \href{https://people.cs.uchicago.edu/~laci/students/guiduli.dir/barry-kiraly.pdf}{authors' manuscript}, pp.~7 and 13.
\item Troy Valiyaparampil. \href{https://hexagonmath.org/2612.04153v2}{Uniqueness at the first Mills number on fourteen vertices}. Hexagon 2612.04153v2, 19 December 2026.
\end{enumerate}
\endgroup
\end{document}